\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage{graphicx,flafter}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Global approximation of the separable Motzkin Gibbs state},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Quantum Physics; Mathematical Physics; Statistical Mechanics},pdfkeywords={quantum Gibbs states, Motzkin spin chain, matrix product operators, operator Schmidt rank, high-temperature separability, sequential memory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pp}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Id}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\allowdisplaybreaks[1]
\title{Global approximation of the separable Motzkin Gibbs state}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}\vspace{.65em}
    {\normalsize\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\vspace{.4em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
At inverse temperature $10^{-6}$ the open two-colored Motzkin chain has a fully separable Gibbs state. We prove that approximating this state on $N$ sites at fixed global trace norm error requires an open-boundary matrix product operator of bond dimension $D$ with $\log D\ge (\log 2-o(1))\sqrt{\log N/\log\log N}$. The error may be any constant below one for arbitrary complex operators, or below two for trace-one complex operators. The proof uses a matrix of coherences on each even interior interval. Mismatched color strings have zero entries, while matched strings have a lower bound independent of the exterior. One fixed onsite measurement preserves a quantitative rank obstruction. High-temperature clustering makes the joint outcomes of separated tests close to a product under the target state alone. A martingale bound combines the tests against a correlated complex alternative. For density operators an affinity estimate gives a stronger finite-size bound. We also determine the leading logarithmic scale of one isolated-chain coherence and give a separate model with equilibrium separators at every fixed positive inverse temperature.
\end{abstract}
\section{Which correlations cost memory?}
A sampler for a separable state can choose a classical label and then prepare a product state. If it must emit sites from left to right, the amount of information it keeps about that label matters. For example, a uniform mixture of perfectly matched left and right classical labels has no entanglement, yet the joint probability matrix is a diagonal matrix of rank equal to the number of labels. The question here is whether a fixed, bounded nearest-neighbor interaction can require increasing memory at a fixed high temperature and a fixed global accuracy. At infinite temperature its Gibbs state is a product. At small positive inverse temperature the answer for one such interaction is yes.

Let $\rho_N=e^{-\beta H_N}/\tr e^{-\beta H_N}$, where $H_N$ is the open Motzkin Hamiltonian in \eqref{eq:H} with two colors. For an operator $M$ on the entire chain write $D(M)$ for its largest operator Schmidt rank over cuts between consecutive sites. This is the smallest common bound on the bond dimensions of an exact open-boundary matrix product operator (MPO) for $M$: successive matrix factorizations of the tensor with paired input and output indices give such a representation. Conversely a bond of dimension $D$ at a cut expresses $M$ as at most $D$ products across that cut. The tensors need not be positive, real or translation invariant. We use natural logarithms, and the trace norm $\norm{X}_1=\tr\sqrt{X^*X}$ without the factor $1/2$. Put $u_N=\sqrt{\log N/\log\log N}$ for large $N$.
\begin{theorem}\label{th:main}
Take $\beta=10^{-6}$. Each $\rho_N$ is a fully separable state on $(\mathbb C^5)^{\otimes N}$. Let $M_N$ be any sequence of complex operators. If for all sufficiently large $N$ one has $\norm{\rho_N-M_N}_1\le\epsilon$ for a fixed $\epsilon<1$, then
\begin{equation}\label{eq:liminf}
 \liminf_{N\to\infty}\frac{\log D(M_N)}{u_N}\ \ge\ \log 2.
\end{equation}
If $\tr M_N=1$, the same conclusion holds for every fixed $\epsilon<2$. More precisely, along a subsequence on which $D(M_N)\le 2^{\lfloor c u_N\rfloor}/2$ for some fixed $0<c<1$, the lower limit of the error is at least one, or at least two if $\tr M_N=1$. For density operators the error on that subsequence tends to two. For the full outcome law of the onsite measurement in Section~\ref{sec:measure}, the corresponding assertions hold in $\ell_1$ for arbitrary complex arrays, complex arrays of total mass one, and probability laws, respectively, with the same cut-rank bounds.
\end{theorem}
The strict error ceilings matter. The zero operator has error one for every $N$. Any product density operator has bond dimension one and error at most two. Thus neither endpoint can replace the strict ceiling. A nonpositive trace-one operator can have error greater than two, so the theorem gives a lower limit, not convergence, for that class. It makes no claim about the accuracy of a local observable or the practical system size needed to see the bound.

\paragraph{Outline.} On an interval of $2n$ sites, consider a run of $n$ colored up steps followed by $n$ down steps in reverse color order. This word is a mountain. The coherence between a mountain and the all-zero word checks the equality of the two color strings even when the interval sits in a much longer chain. A matched pair of strings contributes only $\exp[-n^2\log n+O(n^2)]$ in the isolated chain. To make such a small signal useful at fixed error we test many intervals. The target becomes close to a product of their actual marginal laws after a logarithmic buffer is left between tests. In contrast a competing low-rank tensor can correlate every interval with the preceding ones. Conditioning on a prefix preserves a middle-cut rank bound. Section~\ref{sec:mart} uses that fact even when the prefix masses are complex and can cancel. Section~\ref{sec:global} gives finite bounds and proves Theorem~\ref{th:main}. Section~\ref{sec:marked} replaces mixing by exact conditional independence in a different chain.

\paragraph{Relation to previous work.} Movassagh and Shor introduced the colored Motzkin spin chain and analyzed its ground state \cite{MS}. Menon, Gu and Movassagh \cite[Sec.~2.2]{MGM} give an example in which two different words on a ground-state interval admit the same exterior completion. Here the state has full support and the temperature does not vary with length. Kuwahara, Alhambra and Anshu \cite[Thms.~2--3]{KAA} give subpolynomial global approximation upper bounds in one dimension. In particular their constructive fixed-temperature bound has log bond dimension $O_\beta(\sqrt{\log(N/\epsilon)}\log\log(N/\epsilon))$. Their upper bound also permits a positive approximant: approximate the square root in Hilbert--Schmidt norm, multiply the approximation by its adjoint and normalize the trace. Multiplication at most squares the bond dimension. Their low-temperature lower-bound construction concerns a different regime. Our bound does not determine the optimal logarithmic factors. Local approximations with bond independent of the total length \cite{Huang,AC} control a different norm. For local qubit chains, exact thermal decompositions into low-bond pure states \cite{BCP} or into products over bounded-length blocks \cite[Thm.~1]{PSBM} constrain the ensemble members, not the bond dimension of their average.

Schuch et al.\ \cite{SWVC} repeat a pure block state with a weak component carrying matching binary labels. Their product target yields a bond lower bound against general matrix product states. Malz et al.\ \cite{Malz} use distinguishability on separated intervals to bound preparation depth. Our tests concern a single fixed thermal interaction, and only the target is compared to a product. De las Cuevas, Klingler and Netzer \cite{DKN} distinguish approximate tensor ranks with different local positivity constraints. Their trace-norm upper bounds depend on ambient dimension. Here the alternative can have unrestricted local factors and even complex measured entries. Signed product measures were considered by Steerneman \cite{Steer}. The alternative in our estimate need not be a product, even of signed factors. The convex martingale identity used below is standard, cf.\ \cite{Breg}; the particular lower bound comes from a conditional rank obstruction. We do not assert bibliographic priority for a general probability inequality.

\section{A matrix of colored thermal coherences}\label{sec:model}
Let $s\ge2$, $q=2s+1$, and take the basis $0,u_1,\ldots,u_s,d_1,\ldots,d_s$. A word denotes a computational basis vector, and $0^m$ denotes $m$ zero letters. Define
\begin{align*}
 U_c&=(\ket{0u_c}-\ket{u_c0})/\sqrt2, &
 V_c&=(\ket{0d_c}-\ket{d_c0})/\sqrt2,\\
 W_c&=(\ket{00}-\ket{u_cd_c})/\sqrt2, &
 h&=\sum_c(\pp{U_c}+\pp{V_c}+\pp{W_c})
       +\sum_{c\ne e}\pp{u_cd_e}.
\end{align*}
The boundary projections are $b_L=\sum_c\pp{d_c}$ and $b_R=\sum_c\pp{u_c}$. Thus the chain has a translation-invariant bulk and fixed endpoint terms,
\begin{equation}\label{eq:H}
 H_N=b_L^{(1)}+\sum_{i=1}^{N-1}h_{i,i+1}+b_R^{(N)}.
\end{equation}
Write $Z_N=\tr e^{-\beta H_N}$. The largest diagonal entry of $h$ is $s/2$. Its norm is $J_s=(s+1)/2$: the nonorthogonal family $W_c$ has Gram matrix $(I+\mathbf1\mathbf1^{\mathsf T})/2$, and the remaining projection ranges are orthogonal to its span and to one another. The only off-diagonal moves transport a zero past an up or down letter, or replace $00$ by $u_c d_c$ and conversely. Each matrix element for such a move is $-1/2$.

For a word $x$, remove its zeros and delete adjacent pairs $u_c d_c$ until none remain. This gives a unique reduced word $\red(x)$. Indeed every deletion shortens the word, two overlapping deletions are impossible, and disjoint ones commute. Induction on length identifies the common terminal word of any two deletion sequences. Inserting or deleting a matched pair and transporting a zero therefore preserve $\red$. Thus $H_N$ and $e^{-\beta H_N}$ are block diagonal by reduced word. This says nothing about a restriction of the Gibbs ensemble to a single sector.
For $w=(c_1,\ldots,c_n)$, put $L_w=u_{c_1}\cdots u_{c_n}$ and $R_w=d_{c_n}\cdots d_{c_1}$.
\begin{lemma}[Selection in arbitrary context]\label{lem:selection}
For every interval $I$ of length $2n$ and every $w\ne v$,
$\bra{L_w R_v}\rho_I\ket{0^{2n}}=0$, where $\rho_I=\tr_{I^c}\rho_N$.
\end{lemma}
\begin{proof}
The mountain $L_w R_w$ reduces to the empty word. In $L_wR_v$ the inner matching pairs cancel up to the first disagreement. The remainder $y$ is nonempty and irreducible, begins with an up letter, and ends with a down letter. For every pair of exterior words $A,B$, no deletion is possible at either join of $\red(A)y\red(B)$. Hence
\[
 |\red(AL_wR_v B)|=|\red(A)|+|y|+|\red(B)|>|\red(AB)|.
\]
But $\red(A0^{2n}B)=\red(AB)$. In the exterior partial trace the two exterior words coincide in bra and ket, so each summand is a matrix element between different sectors.
\end{proof}
\begin{example}
For $n=2$ the matches give $2^2$ diagonal entries for two colors. In $u_1u_2d_2d_2$ the remaining mismatch $u_1d_2$ cannot be removed by either exterior. The same reasoning fails for the local word $d_1u_1$. With exterior $u_1$ on the left and $d_1$ on the right, both $u_1d_1u_1d_1$ and $u_1 00d_1$ reduce to the empty word. One must check the particular submatrix, rather than assume that partial trace preserves local sectors.
\end{example}

\subsection{How large is one matched entry?}
Figure~\ref{fig:layers} illustrates how a single layer schedule builds a nested word without moving two letters through the same site at the same time.

\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/layers.pdf}
\caption{A six-site mountain with color string $(1,2,1)$. Each row gives the word after the indicated layer. Each box spans the two sites of an elementary move: the center boxes on odd layers create a pair, and the other boxes transport one letter past a zero. The moves within a row are disjoint. Their independent orderings yield $1!\,2!\,3!\,2!\,1!=24$ distinct shortest histories. The schedule does not count them all.}\label{fig:layers}
\end{figure}

For the isolated chain define
\begin{equation}\label{eq:b}
 m=n^2,\qquad T_n=n!\prod_{a=1}^{n-1}(a!)^2,\qquad
 b_n=q^{-2n}e^{-\beta c_n}\frac{(\beta/2)^mT_n}{m!},
 \quad c_n=\tfrac{s}{2}(2n-1)+2 .
\end{equation}
\begin{lemma}\label{lem:amplitude}
For every fixed $\beta>0$ and all $w$ the entry $\alpha_w=\bra{L_w R_w}\rho_{2n}\ket{0^{2n}}$ satisfies $\alpha_w\ge b_n$. Uniformly in $w$,
\begin{equation}\label{eq:sharp}
 -\log\alpha_w=n^2\log n+O_{\beta,s}(n^2).
\end{equation}
\end{lemma}
\begin{proof}
The real matrix $A=c_n\Id-H_{2n}$ has nonnegative entries. A walk of $m$ moves from $0^{2n}$ to the mountain contributes $2^{-m}$ to the matrix entry of $A^m$. To obtain many such walks, create pair $a$ of color $c_a$ at sites $n,n+1$ at layer $2a-1$. In each subsequent layer move both letters one site outwards until they reach $a$ and $2n-a+1$. At age $j\in\{1,\ldots,n-a\}$ the left and right moves use edges indexed by $n-j$ and $n+j$, where an edge index denotes its left site. The age is the number of layers since birth. Ages of moving pairs in the same layer differ by at least two. If a new pair is due, the other ages are even and at least two. Thus the moves of a layer have disjoint supports. The outer letters of earlier pairs are ahead of those of later pairs until they stop, strictly beyond the latter's destinations. All transports enter zeros, and each creation uses two vacant sites.

The numbers of elementary moves in layers $t=1,\ldots,2n-1$ are $\min(t,2n-t)$. Indeed pair $a$ is born at $t=2a-1$ and transports at $2a\le t\le n+a-1$. This gives $m$ moves in all. Permuting each layer independently yields $T_n$ distinct histories since different first moves at the same vertex alter different edges. All other terms in the exponential series are nonnegative. Its term of degree $m$ gives a raw lower bound $e^{-\beta c_n}(\beta/2)^mT_n/m!$. The partition function is at most $q^{2n}$ by positivity of $H_{2n}$. This proves the claimed lower bound.

For the reverse logarithmic inequality, let the area of a word be the sum over its prefix heights, counting up by one, down by minus one and zero by zero. Each move changes the area by at most one. It takes at least $n^2$ moves to reach area $n^2$ from zero. Difference projectors have zero row sums and the diagonal penalties have nonnegative row sums. Hence every row sum of $A$ is at most $c_n$, and entries of $A^j$ are at most $c_n^j$. For $m>\beta c_n$ the raw entry is bounded by
\[
 e^{-\beta c_n}\sum_{j\ge m}\frac{(\beta c_n)^j}{j!}
 \le (e\beta c_n/m)^m .
\]
The inequality follows from the exponential Markov bound for a Poisson variable of mean $\beta c_n$. Also $Z_{2n}\ge e^{-\beta[(2n-1)J_s+2]}$. Since $c_n=O_s(n)$, the normalized upper bound has logarithm at most $-n^2\log n+O_{\beta,s}(n^2)$. For the lower bound, summing $\log(a!)=a\log a-a+O(\log(a+1))$ gives $\log T_n=n^2\log n-\tfrac32n^2+O(n\log n)$. Substitution in \eqref{eq:b} gives
\begin{equation}\label{eq:stirling}
 -\log b_n=n^2\log n+\big(\tfrac12-\log(\beta/2)\big)n^2+O_{\beta,s}(n\log n).
\end{equation}
This proves \eqref{eq:sharp}. It describes this entry, not all possible rank witnesses.
\end{proof}

\subsection{The exterior-independent amplitude}
For a strictly interior interval $I$ of length $2n$, define
\begin{equation}\label{eq:bi}
 b_n^{\rm int}
 =q^{-2n}\exp[-\beta s(2n+1)/2]\frac{(\beta/2)^{n^2} T_n}{(n^2)!}.
\end{equation}
For two colors $b_n^{\rm int}=b_n$. An estimate containing an ambient factor $q^{-N}$ would not suffice for repeating the test.
\begin{lemma}\label{lem:int}
For any $\beta>0$ and any strictly interior $I$, $\bra{L_wR_w}\rho_I\ket{0^{2n}}\ge b_n^{\rm int}$ for every $w$.
\end{lemma}
\begin{proof}
Decompose $H_N=H_{\rm out}+H_I^0+V$ into exterior terms, interior edges, and the two crossing edges. The physical endpoint terms lie in $H_{\rm out}$, and $H_I^0$ has no endpoint terms. All three parts are positive semidefinite. Each crossing edge has diagonal at most $s/2$ and nonpositive off-diagonals. Thus $C=s\Id-V$ is entrywise nonnegative, and $A_0=-H_{\rm out}-H_I^0$ has nonnegative off-diagonals. Adding a scalar shift makes $A_0$ entrywise nonnegative. Powers of the shifted $A_0+C$ then dominate those of the shifted $A_0$ entrywise, by multiplication and induction. Exponentiating by the positive series and undoing the shift gives
\[
 e^{-\beta H_N}\ \ge_{\rm entrywise}\ e^{-\beta s}e^{-\beta H_{\rm out}}\otimes e^{-\beta H_I^0},
\]
where the tensor product uses the exterior and interior factors. This inequality is not in positive-semidefinite order. Separately $H_N\succeq H_{\rm out}\otimes\Id_I$. The min--max principle compares their ordered eigenvalues, giving $Z_N\le q^{2n} Z_{\rm out}$ with $Z_{\rm out}$ taken on exterior sites only. Summing the entrywise bound over diagonal exterior configurations produces the factor $Z_{\rm out}$ in the numerator. In the remaining raw interior entry the same layer schedules apply with diagonal shift $s(2n-1)/2$. Combining the bounds yields \eqref{eq:bi}.
\end{proof}

\begin{corollary}\label{cor:rank}
Let $M$ be an operator on the $2n$ sites with operator Schmidt rank at most $D$ across the interval midpoint. For $\rho=\rho_I$ on an interior interval use $b=b_n^{\rm int}$, and for the isolated $\rho=\rho_{2n}$ use $b=b_n$. Then
\begin{equation}\label{eq:rank}
 \norm{\rho-M}_1\ge b\sqrt{(s^n-D)_+},\qquad (x)_+=\max(0,x).
\end{equation}
\end{corollary}
\begin{proof}
Apply both operators to $\ket{0^{2n}}$, then project locally onto the spans of the $L_w$ and $R_v$. The coefficient matrix for $\rho$ is diagonal with $s^n$ entries at least $b$. That for $M$ has rank at most $D$, since a product term across the cut produces a product vector. The squared Euclidean error is at least the sum of the smallest $(s^n-D)_+$ squared singular values of the first matrix. The projection is contractive and the initial vector is unit, so the operator norm, hence the trace norm, dominates this Euclidean error.
\end{proof}
In particular the exact rank is at least $s^n$ for every positive inverse temperature. If $\epsilon_n=b_n\sqrt{s^n/2}$ and $L_n=\log(1/\epsilon_n)$, an error of at most $\epsilon_n$ requires $D\ge s^n/2$. By \eqref{eq:stirling}, $n=(\sqrt2+o(1))\sqrt{L_n/\log L_n}$. This is a precision obstruction on the sequence $N=2n$. A different argument is needed to keep the error fixed.

\paragraph{Rewrite-preserving changes to the isolated chain.}
The isolated-column lower bound also explains a limited form of robustness. Suppose a real symmetric local Hamiltonian $H'$ on $2n$ sites has no off-diagonal moves other than the allowed rewrites, retains each elementary move with matrix element at most $-a$ for some $a>0$, and has $\norm{H'}_\infty=O(n)$, where the norm here is the operator norm. Arbitrary uniformly bounded diagonal local potentials are permitted. Use the diagonal shift $c'=\norm{H'}_\infty$, so $c'I-H'$ is entrywise nonnegative. The same $T_n$ histories now contribute at least $a^{n^2}$ each, while $Z'\le q^{2n}e^{\beta c'}$. The matched normalized entries are at least
\[
 q^{-2n}e^{-2\beta c'}\frac{(\beta a)^{n^2}T_n}{(n^2)!}.
\]
The mismatched entries remain zero. Thus a bound of order $\exp[-n^2\log n+O(n^2)]$ from below survives for the matched entries and gives an isolated-chain precision obstruction. No matching upper bound for the perturbed entries is needed here. This argument alone does not yield an ambient-uniform fixed-error theorem for perturbed chains.

\section{A local measurement preserving the obstruction}\label{sec:measure}
The column test in \eqref{eq:rank} is an algebraic operation, not a postselection procedure on a density matrix. We now replace it by one measurement with a controlled linear inverse. Let $\kappa=2q-1$. For each basis vector $a$ use $E_a=\pp{a}/\kappa$. For each $a<b$ use the four effects
\[
 E_{ab,x\pm}=\frac{(\ket a\pm\ket b)(\bra a\pm\bra b)}{2\kappa},
 \qquad
 E_{ab,y\pm}=\frac{(\ket a\pm i\ket b)(\bra a\mp i\bra b)}{2\kappa}.
\]
The contributions at each diagonal position sum to $(1+2(q-1))/\kappa=1$ and the cross terms cancel. Denote the outcome count by $R=q(2q-1)$ and the measurement by $\T(X)_z=\tr(E_z X)$. Its inverse on the range is obtained using
\[
 F_a=\kappa\pp a,\quad
 F_{ab,x\pm}=\pm\kappa X_{ab}/2,\quad
 F_{ab,y\pm}=\pm\kappa Y_{ab}/2,
\]
where $X_{ab}=\ket a\bra b+\ket b\bra a$ and $Y_{ab}=-i\ket a\bra b+i\ket b\bra a$.
The two $x$ effects differ by $X_{ab}/\kappa$, and the two $y$ effects by $Y_{ab}/\kappa$. Thus $\R r:=\sum_z r_zF_z$ recovers the diagonal and both off-diagonal components of every matrix: $\R\T X=X$ holds by complex linearity without a Hermiticity assumption. All $F_z$ have trace norm $\kappa$. On $\ell$ sites the triangle inequality and multiplicativity of the trace norm on products give
\[
 \norm{\R^{\otimes \ell} r}_1\le \kappa^\ell\norm r_{\ell_1}.
\]
A sitewise linear map sends a sum of $D$ products across any cut to such a sum. Combining this observation with Corollary~\ref{cor:rank}, the measured marginal $p_I=\T^{\otimes 2n}\rho_I$ obeys, for every complex array $r$ of middle flattening rank at most $D$,
\begin{equation}\label{eq:delta}
 \norm{p_I-r}_{\ell_1}\ge\delta_n(D):=
 \kappa^{-2n}b_n^{\rm int}\sqrt{(s^n-D)_+}.
\end{equation}
Indeed $\R^{\otimes 2n}r$ has the requisite operator rank, regardless of its trace or sign. For the isolated chain the same bound uses $b_n$ in place of $b_n^{\rm int}$. Every $p_I$ is strictly positive since the reduced Gibbs operator is positive definite and each product outcome effect is nonzero.

Measurement followed by discarding outcomes is contractive in trace norm on \emph{all} matrices. To see this for a POVM $(E_z)$, define the isometry $V\psi=\sum_z E_z^{1/2}\psi\otimes\ket z$. Then $\sum_z u_z E_z=V^*(I\otimes\mathrm{diag}(u_z))V$ has norm at most one whenever $|u_z|\le1$. Trace duality gives $\sum_z|\tr(E_zX)|\le\norm X_1$. Discarding sites is already permitted by using identity effects there.

\section{Testing a correlated complex alternative}\label{sec:mart}
Let $p_j$ be strictly positive probability laws on finite sets $S_j$ and $P=\bigotimes_{j=1}^k p_j$. The competing array $Q$ on $\prod S_j$ may be complex and need not have mass one. Write $P_j,Q_j$ for prefix marginals, including $P_0=1$ and $Q_0=\sum Q$. Given a prefix $h$ of length $j-1$ with $Q_{j-1}(h)\ne0$, set $q_j(x\mid h)=Q_j(h,x)/Q_{j-1}(h)$. No conditional is defined at any other prefix.

\begin{theorem}[Amplification of conditional separation]\label{th:mart}
Suppose that for every such prefix $\norm{p_j-q_j(\cdot\mid h)}_{\ell_1}\ge\delta>0$. Write $e=\norm{P-Q}_{\ell_1}$ and $t=k\delta^2$. Then
\begin{align}
 e<1&\quad\Longrightarrow\quad
 t\le \frac{4(1+e)(2+e)}{(1-e)^2},\label{eq:e1}\\
 Q_0=1,\ e<2&\quad\Longrightarrow\quad
 t\le\frac{16(1+e)(2+e)}{(2-e)^2}.\label{eq:e2}
\end{align}
Consequently $e\ge[1-\sqrt{24/t}]_+$ for arbitrary complex $Q$, and $e\ge[2-\sqrt{192/t}]_+$ when $Q_0=1$. For a probability law $Q$ and $0<\delta\le 2$ one has the stronger estimate
\begin{equation}\label{eq:aff}
 e\ge 2\big[1-(1-\delta^2/4)^{k/2}\big]\ge2(1-e^{-t/8}).
\end{equation}
\end{theorem}
\begin{proof}
Use $P$ as reference measure and define $L_j=Q_j(X_1,\ldots,X_j)/P_j(X_1,\ldots,X_j)$ with $L_0=Q_0$. Since $P_j>0$, this ratio always exists. Conditional averaging over $p_j$ sums the child masses to their parent, so $L_j$ is a complex martingale for the prefix filtration $\mathcal F_j$. Contraction under marginalization gives
\[
 \E|1-L_j|\le e,\qquad \E|L_j|\le 1+e.
\]
At a nonzero parent $l=L_{j-1}$ we have
$\E(|L_j-l|\mid\mathcal F_{j-1})=|l|\norm{p_j-q_j(\cdot\mid h)}_{\ell_1}$.
The bound
\begin{equation}\label{eq:local-drift}
 \E(|L_j-l|\mid\mathcal F_{j-1})\ge\delta |l|
\end{equation}
therefore holds at every prefix: at a zero parent its right side vanishes even when nonzero complex children cancel.

Identify $\mathbb C$ with $\mathbb R^2$ and set $\phi(z)=\sqrt{1+|z|^2}$. The supporting-plane difference satisfies
\begin{equation}\label{eq:breg}
 \phi(x)-\phi(y)-\frac{\operatorname{Re}(\bar y(x-y))}{\phi(y)}
 \ \ge\ \frac{|x-y|^2}{2\phi(y)^2\phi(x)}.
\end{equation}
In fact, put $a=(1,\operatorname{Re}y,\operatorname{Im}y)$ and $b=(1,\operatorname{Re}x,\operatorname{Im}x)$. The left side is $(|a||b|-a\cdot b)/|a|$. Rationalizing, its numerator becomes $|a|^2|b|^2-(a\cdot b)^2=|x-y|^2+[\operatorname{Im}(\bar yx)]^2$. The denominator $|a|(|a||b|+a\cdot b)$ is positive because the first coordinates rule out antiparallel vectors, and is at most $2\phi(y)^2\phi(x)$.

Write $m_j=\E(\phi(L_j)\mid\mathcal F_{j-1})$. The linear term in \eqref{eq:breg} vanishes after conditioning. The Cauchy--Schwarz inequality for $|L_j-l|/\sqrt{\phi(L_j)}$ and $\sqrt{\phi(L_j)}$, followed by \eqref{eq:local-drift}, gives
\[
 m_j-\phi(l)\ge \frac{\delta^2}{2m_j}\left(\frac{|l|}{\phi(l)}\right)^2.
\]
A second application of Cauchy--Schwarz, now averaging over parents with weight $m_j$, yields
\begin{equation}\label{eq:dr}
 \E\phi(L_j)-\E\phi(L_{j-1})
 \ge \frac{\delta^2}{2}\,
 \frac{\big(\E[|L_{j-1}|/\phi(L_{j-1})]\big)^2}{\E\phi(L_j)}.
\end{equation}
The denominator is at most $2+e$ since $\phi(z)\le 1+|z|$. The sum of the left sides is at most $1+e$ since $\phi(L_0)\ge1$.

To use the numerator, note that $|z|/\phi(z)\ge \min(1,|z|)/\sqrt2$ and $\min(1,|z|)\ge1-|1-z|$. Hence for $e<1$ the expectation is at least $(1-e)/\sqrt2$. Sum \eqref{eq:dr} to get \eqref{eq:e1}. If $Q_0=1$, then $\E L_j=1$. The pointwise inequality
\[
 1+\operatorname{Re}z-|1-z|\le2\min(1,|z|)
\]
follows from $|1-z|\ge1-|z|$ for $|z|\le1$, and from $|1-z|\ge\operatorname{Re}z-1$ for $|z|\ge1$. The numerator expectation before squaring is now at least $(2-e)/(2\sqrt2)$ when $e<2$. Summation proves \eqref{eq:e2}. Bounding the right-hand numerators in \eqref{eq:e1} and \eqref{eq:e2} by 24 and 192 gives the displayed floors. Outside the ranges $e<1$ and $e<2$ those floors already hold.

For probabilities put $F(p,q)=\sum_x\sqrt{p(x)q(x)}$. Cauchy--Schwarz applied to the product of the sum and difference of the square roots gives $\norm{p-q}_{\ell_1}/2\le\sqrt{1-F(p,q)^2}$. Each positive-prefix conditional has affinity at most $f=\sqrt{1-\delta^2/4}$. In the sum defining $F(P,Q)$ first sum the last outcomes for each prefix. This bounds $F(P,Q)$ by $f F(P_{k-1},Q_{k-1})$; a zero-probability prefix contributes nothing. Iterating and using $\min(p,q)\le\sqrt{pq}$ proves \eqref{eq:aff}.
\end{proof}

\paragraph{Why a cut bound gives the hypothesis.}
In a sequence of disjoint blocks, fix the physical middle cut of block $j$. A tensor of cut rank $D$ can be written as $\sum_{i=1}^D U_i V_i$ across that cut. Fixing all earlier retained outcomes evaluates only left factors, and summing all later outcomes contracts only right factors. Discarded variables on either side are separately summed out. The unnormalized matrix $Q_j(h,\cdot)$ on the two halves of block $j$ still has rank at most $D$, even if its entries cancel in their sum. When that sum $Q_{j-1}(h)$ is nonzero, division by it preserves the rank. When it vanishes, we use \eqref{eq:local-drift} with $l=0$, not a conditional array. Thus \eqref{eq:delta} supplies the hypothesis of Theorem~\ref{th:mart} for a product of the measured marginal targets. It imposes no independence requirement on the competing tensor. Taking $|Q|$ or its positive part instead would not preserve rank.

\section{Decoupling the tests and proving the bond bound}\label{sec:global}
Figure~\ref{fig:cut} separates the rank argument for the alternative from the factorization estimate for the target.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/physical-cut.pdf}
\caption{Three neighboring test blocks in the unmodified chain (schematic, not to scale). For the alternative, fix all earlier retained outcomes, sum all later outcomes, and discard the gaps. These contractions act separately on the two sides of the dashed cut. Normalization at a nonzero prefix only divides by a scalar. For the target, the gaps instead control the distance between the \emph{unconditional} joint law and the product of its actual block marginals.}\label{fig:cut}
\end{figure}

In this section $s=2$, $q=5$, $\kappa=9$, and $R=45$. We first verify the two separate uses of high temperature.

\paragraph{Separability.}
Each difference projector $\frac12(\ket{ab}-\ket{a'b'})(\bra{ab}-\bra{a'b'})$ is the sum of its two diagonal products, each with coefficient $1/2$, and two Hermitian product terms. Indeed, for $G=\ket a\bra{a'}$, $K=\ket b\bra{b'}$, define $X_G=G+G^*$, $Y_G=-i(G-G^*)$ and similarly for $K$. The two off-diagonal terms together are $-X_G\otimes X_K/4+Y_G\otimes Y_K/4$. All individual factors before scaling have norm one for the transitions here. Thus each edge has $6\cdot4+2=26$ product summands, of norm at most one, each on at most two sites. Each endpoint projection counts as one additional term. A product term overlaps only terms on its own or neighboring edges and possible endpoints, so its degree in the interaction-overlap graph is bounded conservatively by 86. The qudit separability theorem of Bakshi et al.\ \cite[Thm.~4.20]{BLMT} applies to norm-one-bounded product terms of locality $K$ and overlap degree $d$ for $\beta\le (100 K4^K d)^{-1}$. With $K=2,d=86$, $1/275200>10^{-6}$. This certifies full separability uniformly in $N$, not the optimal temperature threshold.

\paragraph{Finite-volume clustering.}
For the covariance bound we use the edge terms as whole operators, not their product expansion. Absorb endpoint projections into the incident edges. The edge norm is at most $J=7/2$ even if both projections are on the same edge. At most $m$ connected sets of $m$ edges contain a given edge of the path, so $m\le2^m$ gives an admissible growth-constant bound of two. Define
\begin{equation}\label{eq:cl}
 r=2e^{7\beta}(e^{7\beta}-1),\qquad
 \xi=1/|\log r|,\qquad C=8/[(\log3)(1-r)].
\end{equation}
Suppose $0<\beta<\frac17\log((1+\sqrt3)/2)$, equivalently $r<1$. Kliesch et al.\ \cite[Thm.~2, Eqs.~(9)--(11), (49)--(50)]{KGKRE} at covariance parameter zero bound ordinary covariance between norm-one observables with distance $d$ by $Ce^{-d/\xi}$ if one support has at most two boundary edges and the distance exceeds the fixed threshold. More explicitly a sufficient integer threshold is
\[
 g_0=\max\!\left(1,\left\lceil\xi\max_{a\in\{1,2\}}
 \left|\log\frac{(\log 3)(1-r)}{a}\right|\right\rceil\right).
\]
Here $a$ is the smaller of the support-boundary sizes. A scalar observable has zero covariance and needs no threshold. This use permits the other support to be disconnected and the chain to be finite. In the sequel the second observable is always a product of nontrivial one-site effects on an entire interior interval, so its support boundary has just two edges. At $\beta=10^{-6}$ one has $r<1.41\cdot10^{-5}$, $\xi<0.090$, $C<7.29$ and $g_0=1$.

\begin{proposition}[Measured factorization]\label{prop:mix}
Assume $0<r<1$, with $r$ as in \eqref{eq:cl}. Retain $k\ge1$ strictly interior blocks of length $2n$ with at least $g\ge g_0$ discarded sites between successive blocks. If $P$ is the actual joint outcome law and $P^\otimes=\bigotimes_{j=1}^k p_j$ the product of its individual block marginals, then
\begin{equation}\label{eq:eta}
 \norm{P-P^\otimes}_{\ell_1}\le\eta:=(k-1)R^{2n}C e^{-g/\xi}.
\end{equation}
\end{proposition}
\begin{proof}
Take $A$ to be the preceding blocks and $B$ the next block. For its outcome $y$ write $d_{xy}=P_{AB}(x,y)-P_A(x)p_B(y)$. For the product effects $E_x$ on $A$, set $O_y=\sum_x\operatorname{sign}(d_{xy})E_x$. Since $(E_x)$ is a POVM and the signs are real in $[-1,1]$, $-I\preceq O_y\preceq I$. Then $\sum_x|d_{xy}|$ is the covariance of $O_y$ and the outcome effect $E_y$ on $B$. Their distance is at least $g$, and $\norm{E_y}\le1$. The clustering bound applies with smaller boundary at most two. Summing over only the $R^{2n}$ possible $y$ bounds the one-step error by $R^{2n}Ce^{-g/\xi}$ regardless of the number of prior outcomes. Tensoring with a probability law preserves $\ell_1$ norm. Telescoping successive joint-minus-product differences now gives \eqref{eq:eta}. This is unconditional factorization under the target, not a mixing statement after rare conditioning.
\end{proof}

\begin{proposition}[Finite bounds on the original chain]\label{prop:finite}
Assume $0<r<1$, with $r$ as in \eqref{eq:cl}. Take $n\ge1$, $g\ge g_0$ and $k=\lfloor(N-2)/(2n+g)\rfloor\ge1$. For an operator with $D(M)\le D$, set $t=k\delta_n(D)^2$ and let $\eta$ be as in \eqref{eq:eta}. For $t>0$ the full trace norm error is bounded below as follows:
\begin{align}
 \norm{\rho_N-M}_1 &\ge [1-\sqrt{24/t}-\eta]_+ &&\text{for every } M,\label{eq:fin1}\\
 &\ge [2-\sqrt{192/t}-\eta]_+ &&\text{if }\tr M=1,\label{eq:fin2}\\
 &\ge [2(1-e^{-t/8})-\eta]_+ &&\text{if }M\succeq0,\ \tr M=1.\label{eq:fin3}
\end{align}
When $t=0$ only the trivial lower bound is asserted.
\end{proposition}
\begin{proof}
Start the first block at site two. Successive starts are $2n+g$ sites apart, leaving the chosen blocks strictly interior. Measure these blocks, obtaining $P$ from $\rho_N$ and a possibly complex array $Q$ from $M$. Each nonzero-prefix conditional of $Q$ has middle rank at most $D$. By \eqref{eq:delta}, Theorem~\ref{th:mart} applies to $P^\otimes$ and $Q$. Measurement preserves total trace and sends states to probabilities. Its norm contraction and Proposition~\ref{prop:mix} yield
\[
 \norm{\rho_N-M}_1\ge\norm{P-Q}_{\ell_1}
 \ge\norm{P^\otimes-Q}_{\ell_1}-\eta.
\]
The three claimed estimates follow. The same proof starts with a complex array approximating the full measured outcome law and uses only marginalization in this last step.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The product-term decomposition verified separability. At the stated temperature choose $n=\lfloor cu_N\rfloor$ and
\[
 g=\max\!\left(g_0,\left\lceil\xi\big(3\log N+2n\log R+\log\max(C,1)\big)\right\rceil\right).
\]
Then $\eta\le N^{-2}$ and $k=\Theta_\beta(N/\log N)$. When $D\le2^n/2$, equations \eqref{eq:stirling} and \eqref{eq:delta} give $-\log\delta_n(D)^2=2n^2\log n+O_\beta(n^2)$ uniformly: the square-root rank factor and measurement penalty change the logarithm by only $O(n)$. Since $2n^2\log n=(c^2+o(1))\log N$, it follows that
\[
 \log(k\delta_n(D)^2)=(1-c^2+o(1))\log N\longrightarrow\infty .
\]
Apply \eqref{eq:fin1}--\eqref{eq:fin3} on the specified subsequences. A fixed error below the relevant floor forces $D(M_N)>2^{\lfloor cu_N\rfloor}/2$ eventually for each $c<1$. Taking logarithms and letting $c$ increase to one proves \eqref{eq:liminf}.
\end{proof}

\paragraph{Memory of a one-pass source.}
Suppose a device emits sites in order without revisiting them. If its only persistent system at a cut is an $m$-dimensional quantum memory, the joint state of past outputs and memory expands in a basis of $m^2$ memory operators. Applying the channel from memory to future outputs yields at most $m^2$ products across this cut. Thus for a density operator generated at fixed error below two,
$\liminf\log m_N/u_N\ge (\log 2)/2$.
A classical source with $K$ hidden states has at most $K$ terms instead and requires $\liminf\log K_N/u_N\ge\log2$. The same classical conclusion holds for sampling the measured output within fixed $\ell_1$ error below two. All persistent controller information and shared randomness must be included. This is a worst-case memory dimension, not a bound on expected memory or on preparation with externally stored classical labels. A periodic MPO with a common bond $\chi$ can cross two bonds per cut and gives only $D\le\chi^2$ for this comparison.

\section{A chain with exact separation at every temperature}\label{sec:marked}
A related model replaces the logarithmic buffers by actual equilibrium separators. It uses a different local Hilbert space, but its global obstruction at fixed $\beta>0$ needs no high-temperature clustering hypothesis. We include it to separate the roles of clustering and conditional rank in the unmodified Hamiltonian.

For bounded nearest-neighbor spin chains, Kimura and Kuwahara \cite[Thm.~1, Eq.~(18)]{KK} bound the covariance of unit-norm observables on intervals at distance $d$ by $C\exp[-\sqrt{d/\xi_\beta}]$ at every fixed finite $\beta>0$. The estimate is uniform in the chain and interval lengths and does not require translation invariance. It controls correlations, not bond dimension or separability. Exact separation by conserved local labels also occurs in a different model: Hida, Takano and Suzuki \cite[Secs.~2 and~4.1]{HTS} use singlet dimers to split a mixed diamond chain into independent clusters.

Extend the active $q$-dimensional site by one state $\ket\#$ and write $P_\#=\pp\#$. Extend $h,b_L,b_R$ by zero on inactive inputs, and replace the edge term in \eqref{eq:H} by
\[
 \widetilde h=h_{\rm act,act}+P_\#\otimes b_L+b_R\otimes P_\#.
\]
The three terms act on orthogonal sectors, giving $\norm{\widetilde h}=J_s$. Keep the physical boundary terms. Conditional on the full pattern $\gamma$ of active and inactive sites, each maximal active run of length $\ell$ has exactly the isolated Hamiltonian $H_\ell$. The endpoint projections in this formula include both terms if $\ell=1$. All marker projections commute with the Hamiltonian. Thus the Gibbs state $\widetilde\rho_N$, without conditioning, is a mixture over the patterns, and conditional states are products of the Gibbs states on their runs. Measure by $P_\#$ and the active-site POVM at every site.

Fix $2n+2\le N$. Partition into $m_0=\lfloor N/(2n+2)\rfloor$ disjoint windows, ignoring the remainder. Let $E_i$ require a marker at both ends and $2n$ active sites inside window $i$, and put $K(\gamma)=\sum_i\mathbf1_{E_i}$. Define
\[
 B_n=J_s(2n+3)+2,\qquad \pi_n=e^{-\beta B_n}q^{2n}/(q+1)^{2n+2},
 \qquad d_n=\kappa^{-2n}b_n\sqrt{(s^n-D)_+}.
\]
Conditioned on any fixed outside marker pattern, $\Prob(E_i)\ge\pi_n$. In fact deleting all terms touching the window leaves a Hamiltonian $H_0$ acting trivially there. The removed operator lies between zero and $B_n I$ since there are at most $2n+3$ touching edges and two endpoints. On the fixed-outside sector the trace exponential of the full operator is bounded above by that for $H_0$. On the invariant $E_i$ subsector it is bounded below by $e^{-\beta B_n}$ times the corresponding trace for $H_0$. Both comparisons use ordered eigenvalues. For $H_0$ the weight of $E_i$ is precisely the window dimension ratio $q^{2n}/(q+1)^{2n+2}$. Averaging over unfixed exterior labels preserves the occurrence lower bound conditional on earlier window indicators. For $0\le z\le1$, successive conditioning then gives
\begin{equation}\label{eq:occur}
 \E z^K\le(1-\pi_n+\pi_n z)^{m_0}.
\end{equation}
\begin{proposition}\label{prop:marked}
At every fixed $\beta>0$, put $v=m_0\pi_n d_n^2$. For $D(M)\le D$ and $v>0$,
\begin{align}
 \norm{\widetilde\rho_N-M}_1
  &\ge 2(1-e^{-v/8}) &&\text{if }M\succeq0,\ \tr M=1,\label{eq:markp}\\
 \norm{\widetilde\rho_N-M}_1
  &\ge (1-e^{-m_0\pi_n/8})[1-\sqrt{48/v}]_+ &&\text{for every }M.\label{eq:markc}
\end{align}
Thus $\liminf_{N\to\infty}\log D(M_N)/u_N\ge\log s$ at fixed error below two for density operators and below one for arbitrary complex operators. We do not assert the below-two bound for trace-one complex operators in the marked model. At $s=2$, $\beta=10^{-6}$ its six-level Gibbs states are also fully separable.
\end{proposition}
\begin{proof}
Let $P,Q$ be the measured target and alternative. Conditioning on a marker pattern means restricting the outcome alphabet at each site separately. Summing unretained outcomes and fixing a retained prefix thus preserve ranks. Under $P$, the selected $K$ runs give a product of the measured isolated-chain marginals. For probability $Q$ the conditional affinity on any pattern with $Q(\gamma)>0$ is at most $f^K$, $f=(1-d_n^2/4)^{1/2}$, by the recursion on the selected runs in Theorem~\ref{th:mart}. Discarding the other sites can only increase affinity by Cauchy--Schwarz. Summing over patterns gives
\[
 F(P,Q)\le \sum_\gamma\sqrt{P(\gamma)Q(\gamma)}f^{K(\gamma)}
 \le (\E_P f^{2K})^{1/2}
 \le (1-\pi_n d_n^2/4)^{m_0/2}.
\]
Using $\norm{P-Q}_{\ell_1}\ge 2(1-F)$ proves \eqref{eq:markp}.

For complex $Q$ restrict to each pattern, marginalize to the selected runs and divide by \emph{target} mass $P(\gamma)>0$. This array can have arbitrary complex mass. It has the conditional ranks needed for the unrestricted part of Theorem~\ref{th:mart}. Indeed, if $T_\gamma$ sums unselected active outcomes, $P^\gamma$ is the product target on the selected runs and $Q^\gamma=T_\gamma Q(\gamma,\cdot)/P(\gamma)$, then
\[
 \norm{P-Q}_{\ell_1}
 =\sum_\gamma\norm{P(\gamma,\cdot)-Q(\gamma,\cdot)}_{\ell_1}
 \ge\sum_\gamma P(\gamma)\norm{P^\gamma-Q^\gamma}_{\ell_1}.
\]
This step does not divide by any mass of the alternative. From \eqref{eq:occur} at $z=1/2$ and Markov's inequality,
\[
 \Prob(K<m_0\pi_n/2)\le 2^{m_0\pi_n/2}(1-\pi_n/2)^{m_0}\le e^{-m_0\pi_n/8}.
\]
On the remaining patterns $K d_n^2\ge v/2$, which proves \eqref{eq:markc}. The trace-one estimate for complex arrays is not applied separately on these patterns: their masses are $Q(\gamma)/P(\gamma)$, not necessarily one.

Here $-\log\pi_n=O_{\beta,s}(n)$ and $-\log d_n^2=2n^2\log n+O_{\beta,s}(n^2)$ for $D\le s^n/2$. With the choice $n=\lfloor c u_N\rfloor$ from Theorem~\ref{th:main}, $\log v=(1-c^2+o(1))\log N$ and $m_0\pi_n\to\infty$. Finally the two new edge terms add two product summands. For $s=2$ there are 28 per edge, so the same conservative degree $3\cdot28+2=86$ allows the identical separability estimate.
\end{proof}

\section{Finite checks and limits of the estimate}
The context identity in Lemma~\ref{lem:selection} can be tested without computing a thermal state. For two colors, $n=1,\ldots,4$, and left and right exterior words each of length at most two, exhaustive reduction gives 28,830 matched and 297,910 mismatched cases, with no exception. Independent directed enumeration of the shortest uncolored paths for $n=1,\ldots,5$ gives $1$, $4$, $184$, $231\,880$, and $14\,848\,499\,128$. The layer counts are respectively $1$, $2$, $24$, $3\,456$, and $9\,953\,280$. They are lower bounds, not an enumeration formula.

Figure~\ref{fig:therm} compares direct thermal checks to the interior amplitude bound with one exterior site on each side. In each case the mismatched entries vanish. At $\beta=1$, dividing the computed raw entry by the partition upper bound gives $6.1268\times10^{-3}$ for $N=4$ and $2.0247\times10^{-6}$ for $N=6$. The corresponding analytic lower bounds are $9.9574\times10^{-4}$ and $5.6150\times10^{-8}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{figures/thermal-checks.pdf}
\caption{Finite matched-coherence checks on intervals of length $2n=N-2$ with two colors. The triangle is the analytic bound \eqref{eq:bi}. The circle divides the computed raw partial-trace entry by an \emph{upper bound} on $Z_N$ and is therefore a lower estimate of the normalized entry. Diamonds use the computed partition function, available only for $N=4$. These temperatures test the local estimate, not the high-temperature clustering threshold or the asymptotic bond bound.}\label{fig:therm}
\end{figure}

At $N=4$ and $\beta=1$, a dense matrix exponential gives $Z_4\simeq155.09037$. Dividing the raw matched entry, assembled from selected columns computed by the sparse exponential action, by $Z_4$ gives $0.0137830$. For the nonmountain $d_1u_1$ versus $00$ the normalized coherence is about $2.20\times10^{-4}$. This exhibits the limit of the contextual selection argument.

Separate finite tests check \eqref{eq:breg} at 50,000 complex pairs, the numerator identity at 1,000 pairs of Gaussian integers, and \eqref{eq:dr} for a complex rank-two tensor train against four nonidentical block laws. Writing $U$ and $V$ for two product laws, the test uses $Q=U+0.03iV$ and a second, unit-mass array $Q_1=U+0.03i(V-U)$. Their errors are about $0.38237$ and $0.38164$, respectively. Both use $\delta=1/30$ although their computed minimum conditional separations exceed $0.137$. An additional cancellation example checks zero parents with nonzero children at $\delta=0$. It is an indexing check, not evidence for a positive separation. These calculations are finite checks of the formulas, not tests of the asymptotic chain length.

The bounds use a global error and high-order coherences whose sizes are exceptionally small. For example, in the marked model the continuous estimate for $\log N$ at which the exponent in \eqref{eq:markp} first reaches one at $n=4$, $s=2$, $D=2^n/2$, and $\beta=10^{-6}$ is about 578. It is a sufficient-size estimate for this witness, not a lower bound on the onset of any physical effect.

Full separability and exponential clustering are consistent with this result. Neither asserts that the entire measured joint law has bounded cut ranks. Conversely, the method depends on exact reduced-word selection and on entrywise thermal positivity. It supplies no uniform tolerance to perturbations that introduce sector-changing transitions. Equation~\eqref{eq:sharp} limits improvement by counting additional paths for this column but places no restriction on other witnesses.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, critique, and figures. Astra 6.2 assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}